\documentclass[11pt,a4paper]{article}
\usepackage[margin=18.5mm,top=21mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\usepackage{titling}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\CA}{\mathrm{CA}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Dirac}{\mathrm{Dirac}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\gh}{\widehat{g}}
\title{Contact Density and Conditional Jump Statistics\\in Fixed-Level Colossally Abundant Contact Sets}
\author{Louis Milhiet}
\date{December 2026}
\hypersetup{pdftitle={Contact Density and Conditional Jump Statistics in Fixed-Level Colossally Abundant Contact Sets},pdfauthor={Louis Milhiet},pdfsubject={Independent researcher; ORCID: 0009-0008-0059-3244; 2020 MSC: Primary 11N37; Secondary 11N64, 11N05, 60K05},pdfkeywords={colossally abundant numbers, contact density, prime gaps, Borel distribution, renewal processes, supporting margins}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
For the fixed-level contact sets on the classical colossally abundant tail, we prove conservation of normalized supporting margins, an explicit lower contact-density bound and a strict upper bound for every $\alpha\in]0,1[$. For each fixed jump-size threshold, a positive proportion of elementary transitions belongs to jumps meeting that threshold. Under fixed-block convergence of normalized consecutive prime gaps to independent unit exponentials, the contact density tends to $\alpha$ and successive contact spacings and prime-factor jumps have joint empirical Borel$(1-\alpha)$ product laws, with first empirical moments tending to $1/\alpha$. Under the same hypothesis the contact margins have unit exponential empirical law, with a product law jointly with consecutive face lengths. We give a self-contained supporting-line proof of the renewal law arising from Giraud's gravitational clustering model and transfer it to the arithmetic hull by margin conservation, without a growing-window prime-gap hypothesis.
\end{abstract}
\section{Introduction and main results}
Musin's fixed-level question [8, v1, \S3.7] asks whether consecutive contacts can have quotients with arbitrarily many distinct prime factors. This differs from varying the order and comparing successive first contacts [8, v1, Theorem 3.12]. The affirmative answer for power abscissas $\alpha\in]0,1[$ was established in [7]. Related uniqueness and divisibility results are developed in Musin's revised preprint [9, v2, Theorem 3.6]. We now study the density of contacts, the sizes and frequencies of their jumps, and the strengths of their supporting lines.
\subsection{Notations and objects of study}
All logarithms are natural. For $n\in\N^*$, define
\[
\sigma(n)=\sum_{d\mid n}d,\qquad \rho(n)=\frac{\sigma(n)}n.
\]
A positive integer is classically colossally abundant (CA) if it globally maximizes $\rho(n)n^{-\varepsilon}$ for some $\varepsilon>0$. We include all maximizers at a tied parameter. Let $\CA$ denote their set, and put
\[
n_*=55440,\qquad D=\{n\in\CA\mid n\ge n_*\}.
\]
For fixed $k\in\N^*$ and $\alpha\in]0,1[$, set
\[
X(n)=(\log n)^\alpha,\qquad Y(n)=\rho(n)^k,\qquad \delta=1-\alpha.
\]
As in [7], write $C_{k,\alpha}$ for the contact set: it consists of $n\in D\setminus\{n_*\}$ for which some $\lambda\ge0$ satisfies
\[
Y(n)-\lambda X(n)\ge Y(m)-\lambda X(m)\qquad (m\in D).
\]
Enumerate $D$ as $a_1=n_*<a_2<\cdots$, and put $x_i=X(a_i)$, $y_i=Y(a_i)$. Let $I_i=\mathbf{1}_{\{a_i\in C_{k,\alpha}\}}$ be the contact indicator, and enumerate $C_{k,\alpha}$ as $b_j=a_{c_j}$, where $c_j$ are the successive contact indices. The reference participates in comparisons and the density denominator but is not counted ($I_1=0$). By [7], contacts are cofinal, $b_j\mid b_{j+1}$, and
\[
\limsup_{j\to+\infty}\omega\left(\frac{b_{j+1}}{b_j}\right)=+\infty.
\]
We quantify this result using three sequences:
\[
D_N=\frac1N\sum_{i\le N} I_i,\qquad L_j=c_{j+1}-c_j,\qquad W_j=\omega\left(\frac{b_{j+1}}{b_j}\right).
\]
Here $\omega$ counts distinct prime factors. $L_j-1$ is the number of skipped CA states; a face is the interval between consecutive contacts, retaining collinear supporting vertices as separate contacts.

Let $\ell_i$ be the least left secant slope and $r_i$ the greatest right secant slope at $i\ge2$. The normalized supporting margin is
\[
H_i=i\,(\log\ell_i-\log r_i)_+,\qquad H_1=0.
\]
Write $\gh_i=(z_{i+1}-z_i)/\log z_i$, where the threshold coordinate $z_i$ of edge $i$ is defined in Section 2. The geometric meaning of $H_i$ and $L_j$ is shown in Figure 1.
\begin{figure}[H]
\centering
\includegraphics[width=.76\linewidth]{figure1.pdf}
\caption{Schematic CA hull (not prime data). Filled circles are contacts and open circles are skipped states. The two dotted supporting lines illustrate the adjacent fitted slopes at $i=c_{j+1}$; their logarithmic ratio, multiplied by $i$, is the supporting margin. The marked face contains three elementary transitions.}
\end{figure}
\subsection{Organization of the results}
The common step is to pass from the classical prime-power transitions to the local slopes and the global supporting margins. Conservation then gives the lower density estimate and controls the difference between finite-window and global margins. The strict upper bound and the abundance of large jumps follow separately from short prime clusters. Under PG (stated below), the local model is an integrated exponential walk. Its Borel renewal law and margin law then give the exact arithmetic statistics by conservation.
\begin{figure}[H]
\centering
\includegraphics[width=.76\linewidth]{figure2.pdf}
\caption{Proof dependencies. The upper diagram is unconditional; the lower diagram requires PG. The comparison of face lengths and prime-factor counts uses the sparse exceptional transitions.}
\end{figure}
\subsection{Main theorems}
\begin{theorem}[Conservation of supporting margins]
For every fixed $k\in\N^*$ and $\alpha\in]0,1[$,
\begin{equation}
\frac1N\sum_{i=2}^NH_i\longrightarrow\alpha,\qquad 0\le H_i\le(1+o(1))I_i\gh_i.
\end{equation}
\end{theorem}
\begin{theorem}[Unconditional arithmetic statistics]
For every fixed $k\in\N^*$ and $\alpha\in]0,1[$,
\begin{equation}
\left(1-\sqrt{3.454\,\delta}\right)_+^2\le\liminf_N D_N\le\limsup_N D_N\le1-c_{k,\alpha},
\end{equation}
where $c_{k,\alpha}>0$. For every fixed integer $M\ge2$,
\begin{equation}
\liminf_{N\to+\infty}\frac1N\sum_{c_{j+1}\le N,\ W_j\ge M}L_j>0.
\end{equation}
Moreover $0\le\sum_{j=1}^J(L_j-W_j)=o(c_{J+1})$ as $J\to+\infty$.
\end{theorem}
The lower bound in (2) is positive when $\alpha>1-1/3.454$. Equation (3) concerns elementary transitions, not the proportion of contact pairs with $W_j\ge M$. These two notions of frequency need not agree.

The probability model is an integrated walk, not a walk with independent height increments as in the related theory of concave majorants [1]. It corresponds to the unit-mass case of Giraud's clustering model [6], following earlier work of Sheth and Pitman [11]. We state the known renewal law in the contact notation needed for the arithmetic transfer. Let $(e_i)_{i\in\Z}$ be independent unit exponentials and define bilateral slopes and heights by
\[
S_{i+1}-S_i=\delta-e_i,\qquad Y_i-Y_{i-1}=S_i,
\]
up to affine additions to the heights. A model contact is a lattice point admitting a global supporting line from above, with no sign restriction on its slope. Write $C$ for the resulting contact set.
\begin{theorem}[Two-sided Borel renewal law; cf. Giraud [6]]
For $\delta\in[0,1[$ and $\alpha=1-\delta$, the set $C$ is stationary and ergodic, almost surely cofinal in both directions, with $\Prob(0\in C)=\alpha$. Conditional on $0\in C$, enumerate consecutive face lengths $(L_j)_{j\in\Z}$, with $L_0$ immediately to the right of zero and $L_{-1}$ immediately to its left. They have joint law
\[
\Law\big((L_j)_{j\in\Z}\mid0\in C\big)=\bigotimes_{j\in\Z}p_\bullet(\delta),\qquad p_m(\delta)=\frac{e^{-m\delta}(m\delta)^{m-1}}{m!},
\]
for $m\ge1$, with $p_1(0)=1$ and $p_m(0)=0$ for $m>1$. If $M_j$ denotes the supporting-slope drop at the corresponding contact (with $M_0$ at zero), then under the same conditioning the marks are iid unit exponentials, independent of all face lengths. Almost surely the lattice contact density is $\alpha$; among successive faces in either direction the empirical frequency of length $m$ tends to $p_m(\delta)$ and the mean length tends to $1/\alpha$.
\end{theorem}
The essential probabilistic conclusions are contained in Giraud's Poisson-cloud theory [6, Sections 3.2 and 4, Theorem 2]. Section 5 gives a self-contained proof in the contact formulation, adapted to the supporting-margin analysis needed for the arithmetic transference. We make no priority claim for the renewal law or its proof.

Let $p_j$ denote the increasing primes and $g_j=(p_{j+1}-p_j)/\log p_j$. In the context of conditional Poissonian prime statistics (see Gallagher [12] and Leung [13]), we use the following unproved fixed-block hypothesis.

\noindent\textbf{Hypothesis PG.} For every fixed integer $r\ge1$, the empirical law of $(g_j,\ldots,g_{j+r-1})$, over $1\le j\le n$, converges weakly as $n\to+\infty$ to the product of $r$ unit exponential laws.
\begin{theorem}[Conditional exact arithmetic statistics]
Under PG, for every fixed $k,\alpha$ as above,
\[
D_N\longrightarrow\alpha.
\]
For fixed $r\ge1$ and positive integers $m_1,\ldots,m_r$, the empirical frequency, among $1\le j\le J$, of the event $L_{j+h-1}=m_h$ for all $1\le h\le r$ tends to $\prod_{h=1}^r p_{m_h}(\delta)$. The same holds for $W$ in place of $L$. In addition, the site-rooted empirical margin measure converges weakly:
\begin{equation}
\frac1N\sum_{i=1}^N\Dirac_{H_i}\Longrightarrow(1-\alpha)\Dirac_0+\alpha\Exp(1),\qquad H_1=0.
\end{equation}
At contact roots, the joint empirical law of $r$ consecutive lengths and their $r+1$ endpoint margins is $p_\bullet(\delta)^{\otimes r}\otimes\Exp(1)^{\otimes(r+1)}$; the same holds with $W$ in place of $L$. In particular, both marginal length and jump laws tend to Borel$(\delta)$ and
\[
\begin{gathered}
\frac1J\#\{j\le J\mid L_j=1\}\longrightarrow e^{-\delta},\\
\frac1J\#\{j\le J\mid L_j=1,\ b_{j+1}/b_j\ \text{prime}\}\longrightarrow e^{-\delta},\\
\frac1J\sum_{j\le J}L_j\longrightarrow\frac1\alpha,\qquad \frac1J\sum_{j\le J}W_j\longrightarrow\frac1\alpha.
\end{gathered}
\]
\end{theorem}
Thus, conditionally on PG, the limiting contact-rooted frequency of $W_j=m$ and $H_{c_j}>t$ for $t\ge0$ is
\[
p_m(1-\alpha)e^{-t}=\frac{e^{-m(1-\alpha)}[m(1-\alpha)]^{m-1}}{m!}e^{-t}.
\]
The conclusions of Theorem 4 are independent of fixed $k$. They concern empirical joint laws, not stochastic independence of the deterministic arithmetic sequence. No arithmetic second-moment convergence is asserted.
\section{Classical transitions and elementary slopes}
Write $t_i=\log a_i$, $R_i=\log\rho(a_i)$ and $s_i=(y_i-y_{i-1})/(x_i-x_{i-1})$ for $i\ge2$. For a prime $p$ and $b\ge1$, define
\[
F(p,b)=\frac{\log(1+1/(p+\cdots+p^b))}{\log p},\qquad \phi(z)=\frac{\log(1+1/z)}{\log z}.
\]
By the classical multiplicative maximization rule (see [2, 7]), the increment from exponent $b-1$ to $b$ is mandatory when $F(p,b)>\varepsilon$, forbidden when $F(p,b)<\varepsilon$, and optional at equality. For each $p$ these thresholds decrease strictly with $b$. There are finitely many events above any fixed positive threshold. Define the coordinate of an event by $\phi(z)=F(p,b)$; $\phi$ decreases strictly from infinity to zero on $]1,+\infty[$. First-prime events have $z=p$, and all events have $z\ge p$.

At any critical parameter there are at most two simultaneous events (see also Erd\H{o}s--Nicolas [10, Proposition 4]). Indeed $p^\varepsilon=1+1/(p+\cdots+p^b)$ is rational, but $\varepsilon$ cannot be rational: a rational power $p^{u/v}$ in lowest terms is rational only if $v=1$, and a positive integer power is at least two. Three simultaneous events would involve three different primes with rationally independent logarithms. The six exponentials theorem applied to $1,\varepsilon$ and these three logarithms would make one of the six rational numbers $p,q,r,p^\varepsilon,q^\varepsilon,r^\varepsilon$ transcendental [4]. At a double event with $p<q$ the ordered optional states are $A,Ap,Aq,Apq$, with log widths $\log p,\log(q/p),\log p$. All three edges share the same threshold coordinate. At most one event at a level is a first-prime event. The reference is a noncritical maximizer by [7].
\begin{lemma}[Full-sequence estimates]
Assign each edge the coordinate $z_i$ of its critical level. Then
\begin{equation}
z_i\le z_{i+1},\qquad 0<t_i-t_{i-1}\le\log z_i,\qquad R_i-R_{i-1}=\phi(z_i)(t_i-t_{i-1}).
\end{equation}
As $i\to+\infty$,
\begin{equation}
i\sim z_i/\log z_i,\qquad t_i\sim z_i,\qquad \rho(a_i)\sim e^\gamma\log z_i,\qquad \frac1N\sum_{i=2}^{N}\gh_i\to1.
\end{equation}
All but $o(N)$ edges through index $N$ are untied first-prime events. For every fixed radius, ordinary prime-index windows and CA-index windows align in order outside a zero-density set of roots.
\end{lemma}
\begin{proof}
Equality of $R-\varepsilon t$ at tied states gives (5), with the widths computed above. Through coordinate $X$, any event with $b\ge2$ satisfies $p^b\log p\ll X\log X$, by $\phi(X)\le F(p,b)\le1/(p^b\log p)$. Hence $p\ll\sqrt{X\log X}$ and $b\ll\log X$. The number of such events is $O(E(X))$, where $E(X)=\sqrt X(\log X)^{3/2}$. Mark as exceptional every higher-power single edge and all three edges at every double level. There are $O(E(X))$ exceptional edges; each double level contains a higher-power event, so the number of omitted ordinary prime roots is also $O(E(X))$.

Counting events and the extra tied states yields $i=\pi(z_i)+O(E(z_i)+1)$. Counting the selected prime increments in the integer itself gives $t_i=\vartheta(z_i)+O((E(z_i)+1)\log z_i)$, even at a partially traversed level. The prime number theorem (PNT) proves the first two asymptotics. In the Euler product for $\rho(a_i)$, every fixed prime's exponent tends to infinity, and the product of numerator factors $1-p^{-b_i(p)-1}$ tends to one by summable domination of their logarithms by $O(p^{-2})$. The support includes all primes below $z_i$ and at most one optional fresh prime at $z_i$ is missing. Mertens' product theorem gives the third asymptotic.

Every sufficiently large prime occurs as a threshold. The PNT gives $z_{i+1}/z_i\to1$; repeated levels contribute zero. Comparing each normalized gap with $\int_{z_i}^{z_{i+1}}du/\log u$ gives the mean in (6), since the logarithmic integral is asymptotic to $z_N/\log z_N$. Align an untied first-prime edge at $p_j$ with its right vertex $i$. Then $i/j\to1$ and all unmatched roots have density zero. Each exceptional edge or omitted prime spoils only a bounded number of fixed-radius roots. This proves alignment without deleting any points from the global hull.
\end{proof}
\begin{lemma}[Slope estimates]
On the full sequence,
\begin{equation}
s_i\sim Ci^{-\alpha}(\log i)^{k-1-\alpha},\qquad C=ke^{k\gamma}/\alpha.
\end{equation}
For adjacent untied first-prime edges at $p<q$ with $q-p\le K\log p$, uniformly for fixed $K$,
\begin{equation}
\frac p{\log p}\log\frac{s_q}{s_p}=\delta-\frac{q-p}{\log p}+o(1).
\end{equation}
Here the slope subscripts $p,q$ identify the corresponding edges. On any fixed clean block with normalized gaps bounded by $K$, the horizontal widths have ratios tending uniformly to one.
\end{lemma}
\begin{proof}
Linearly interpolate $R$ in $t$ on edge $i$. The Cauchy mean-value theorem gives an interior point $u_i$ such that
\begin{equation}
s_i=(k/\alpha)\phi(z_i)e^{kR(u_i)}u_i^{1-\alpha}.
\end{equation}
Here $u_i\sim z_i$, $e^{R(u_i)}\sim e^\gamma\log z_i$ by Lemma 1; $\phi(z)\sim1/(z\log z)$ gives (7).

For (8), let $t$ be the log integer before $p$ enters, $d=\log p$, $d'=\log q$, and put $A(w)=(1+1/w)^k-1$, $M(t,d)=\int_0^1(t+ud)^{\alpha-1}du$. Exactly,
\[
\log\frac{s_q}{s_p}=k\log(1+1/p)+\log\frac{A(q)}{A(p)}-\log\frac{d'}d+\log\frac{M(t,d)}{M(t+d,d')}.
\]
The first and third terms are $O_K(1/p)$; since $(\log A)'(w)=-1/w+O_k(w^{-2})$, the second is $-(q-p)/p+O_K((\log p)^2/p^2)$. Taylor expansion gives
\[
\log M(t,d)=(\alpha-1)\log t+\frac{(\alpha-1)d}{2t}+O_\alpha((d/t)^2).
\]
With $t\sim p$ and $d'-d=O_K(\log p/p)$, the last term of the ratio equals $\delta d/t+O_{\alpha,K}((\log p)^2/p^2)$. This proves (8). For a fixed bounded-gap block all primes are asymptotic to its root $p$, so the common scaling factor is $p/\log p$, and widths $\alpha dM(t,d)\sim\alpha p^{\alpha-1}\log p$ have the asserted ratios.
\end{proof}
\section{Conservation of supporting margins}
\begin{lemma}[Global hull and conservation]
The face crossing any cutoff $N$ has length $o(N)$. The fitted slopes $\mu_i$ of the global upper hull on elementary edge $i$ satisfy the asymptotic (7). The identities and bounds in (1) hold; moreover the domination bound holds without $I_i$ for the positive margin obtained by restricting both secants to any finite radius.
\end{lemma}
\begin{proof}
Include the reference geometrically (it admits a sufficiently steep supporting line). All secants are positive by (5); right secants tend to zero since $y_i/x_i\to0$. Thus $i$ is a contact precisely when $\ell_i\ge r_i$. Consecutive geometric contacts $u<v$ bound a globally supporting chord: its slope $\mu$ lies between supporting slopes at the endpoints, so its line dominates outside $[u,v]$. If an interior point were above it, maximizing $y-\mu x$ would give an interior contact; equality also makes that interior vertex a contact when the line supports. All internal points therefore lie strictly below the chord. Adjacent chord slopes decrease weakly, yielding the least concave majorant, with collinear contacts retained.

On a nonsingleton face, $s_{u+1}<\mu<s_v$. Define $f(i)=Ci^{-\alpha}(\log i)^{k-1-\alpha}$. For any $\eta>0$, if $v/(u+1)\ge1+\eta$ at a late face, eventual decrease of $f$ and (7) imply $s_v/s_{u+1}\le(1+\eta)^{-\alpha}+o(1)<1$, a contradiction. Thus $v/(u+1)\to1$ uniformly along late faces. Cofinality then gives the cutoff assertion. On a face the fitted slope is the positive-width weighted mean of its elementary slopes. Since $f(h)/f(i)\to1$ uniformly for $h,i$ in a late face, $\mu_i\sim f(i)$.

At a contact the extremal secants equal the adjacent fitted slopes; at a noncontact the positive margin is zero and the fitted slope does not change. This also handles a collinear contact, whose corner margin is zero. Consequently
\[
H_i=i(\log\mu_i-\log\mu_{i+1}),\qquad \sum_{i=2}^NH_i=\sum_{i=2}^N\log\mu_i+\log\mu_2-N\log\mu_{N+1}.
\]
Substitute $\log\mu_i=\log C-\alpha\log i+(k-1-\alpha)\log\log i+o(1)$. The log term divided by $N$ tends to $\alpha$ by Stirling's formula, the log-log difference tends to zero (by truncating to $i\ge\varepsilon N$, or summation by parts), and the $o(1)$ terms vanish in the mean.

For domination, the local comparisons include the two adjacent edges, so any positive local or global margin is at most $i(\log s_i-\log s_{i+1})_+$. The factor $e^{kR(u_i)}u_i^{1-\alpha}$ in (9) is increasing with the edge index. Hence this bound is at most $i\log(\phi(z_i)/\phi(z_{i+1}))$. Since $-(\log\phi)'(z)\sim1/z$ and $i\sim z_i/\log z_i$, it is at most $(1+o(1))\gh_i$, also when $z_{i+1}=z_i$. Noncontacts have zero global margin. This proves the lemma and Theorem 1.
\end{proof}
\section{Unconditional density and jump estimates}
\subsection{Lower density from a prime-pair sieve}
We use the uniform upper bound for logarithmic-power shifts in Bazzanella--Languasco--Zaccagnini [3, Lemma 2 and subsequent remarks], attributed there to Fouvry--Grupp. In weighted prime-pair notation, for any fixed $A,\varepsilon>0$ and even $h\le(\log X)^A$, the sum of $\log p\log(p+h)$ over prime pairs with $p,p+h\le X$ is at most $(B+\varepsilon)S(h)X$ for sufficiently large $X$, with $B=3.454$. In our normalization
\[
S(2n)=2c_0\prod_{p\mid n,\ p>2}\left(1+\frac1{p-2}\right),\quad c_0=\prod_{p>2}\left(1-\frac1{(p-1)^2}\right),\quad S(2n-1)=0.
\]
For clarity, the mean over all shifts is one: writing the product as a divisor sum with $f(d)=\prod_{p\mid d}(p-2)^{-1}$ for odd squarefree $d$ (and zero otherwise), we have $\sum f(d)/d=1/c_0$. Dominated convergence gives $Y^{-1}\sum_{n\le Y}S(2n)\to2$, and hence
\begin{equation}
\sum_{1\le h<H}(H-h)S(h)\sim H^2/2.
\end{equation}
Fix $t>0$, $H=\lfloor t\log X\rfloor$, and let $P_X(n)$ count primes in $]n,n+H]$ for integer $1\le n\le X$. Use uniform averaging over these starts. By double counting and the PNT, $\E_X P_X\to t$ (endpoint errors are $O(H^2/X)$). Let $C_X(h)$ count pairs of difference $h$ through $X'=X+H$. To pass to the unweighted sieve, discard $p\le X'/\log^4X'$, then divide by $(\log X'-4\log\log X')^2$. For even $h<H$ this gives
\[
C_X(h)\le(B+\varepsilon)(1+o(1))S(h)\frac{X'}{\log^2 X'}+\pi(X'/\log^4 X').
\]
Odd shifts have at most one pair. The factorial second moment is bounded by $2X^{-1}\sum_{h<H}(H-h)C_X(h)$. Using (10), the small-prime error is $o(1)$, and letting $\varepsilon\downarrow0$ yields $\limsup\E_X P_X^2\le t+Bt^2$. Cauchy--Schwarz therefore gives
\begin{equation}
\limsup_X\Prob_X(P_X=0)\le1-\frac{t}{1+Bt}.
\end{equation}
For the direct CA conversion take $X=\lfloor z_{N+1}\rfloor$ and $H=\lfloor t\log X\rfloor$. Except for $O(1)$ initial or endpoint starts, every integer start $n\le X$ belongs to a half-open threshold interval $[z_i,z_{i+1}[$, $2\le i\le N$. Its interior contains no prime: every prime beyond the initial cutoff is a threshold. If $]n,n+H]$ contains a prime, then $n+H\ge z_{i+1}$. The number of such starts in this interval is at most
\[
1+\min(z_{i+1}-z_i,H)\le1+\log z_{N+1}\min(\gh_i,t).
\]
Repeated thresholds have empty intervals. Summing and dividing by $X$, using $N\log z_{N+1}/X\to1$ and $N/X\to0$, shows from (11) that $\liminf_N N^{-1}\sum_{i=2}^N\min(\gh_i,t)\ge t/(1+Bt)$. Subtract this from the unit gap mean in (6) to get
\begin{equation}
\limsup_N\frac1N\sum_{i=2}^N(\gh_i-t)_+\le1-\frac{t}{1+Bt}.
\end{equation}
The estimate holds on arbitrary complete CA prefixes.

By (1), the mean of $I_i\gh_i$ has lower limit at least $\alpha$. Since $I_i\gh_i\le tI_i+(\gh_i-t)_+$, (12) implies
\[
\liminf_N D_N\ge\frac1{1+Bt}-\frac\delta t.
\]
For $B\delta<1$ the maximum over $t>0$ occurs at $t=\sqrt\delta/[\sqrt B(1-\sqrt{B\delta})]$ and equals $(1-\sqrt{B\delta})^2$; otherwise the supremum is zero. This proves the lower bound in (2).
\subsection{Positive proportions of short clusters}
By Mastrostefano [5, Theorem 1.1], for each fixed $M\ge2$ and every sufficiently small fixed $\lambda>0$, at least $cX$ integer starts $n\le X$ have exactly $M$ primes in $[n,n+\lambda\log n]$ for all sufficiently large $X$, with $c>0$. Choose $\lambda<\delta/4$ in that range. Apply the result through $X/2$ and remove a small initial fraction of the starts so that all remaining $n$ are comparable to $X$. There are still $\gg X$ starts and their windows end below $X$. Each higher-power threshold spoils at most $\lambda\log X+2$ starts, so by Lemma 1 the number spoiled is $O(\sqrt X(\log X)^{5/2})=o(X)$. Double levels are removed by this test, including at the endpoints.

In each remaining window the $M$ fresh primes enter on consecutive ordinary edges. Their normalized gaps are at most $\lambda+o(1)$. Lemma 2 shows that successive elementary slopes are strictly increasing for large $X$. Every one of the $M-1$ internal vertices lies strictly below the chord through its immediate neighbors, hence is not a global contact. With $M=2$, mark the vertex just after the first prime enters. Any vertex is marked by at most $\lambda\log X+2$ starts. There are therefore $\gg X/\log X$ distinct skipped vertices before coordinate $X$. Taking $X=z_N$ and using $N\sim X/\log X$ proves the upper bound in (2).

For general $M$, all $M$ consecutive edges belong to a single face. The two bounding contacts are unique classical maximizers at noncritical parameters ([7, Lemmas 3--4]; see also [9]). These parameters are in decreasing order, so the entire fresh-prime block enters between the two contacts and $W_j\ge M$. Mark the first edge of every good window; the same multiplicity bound gives $\gg X/\log X$ distinct marked edges in such faces. The face crossing $N$ costs $o(N)$ by Lemma 3. For $X=z_N$ this proves (3) for completed faces.

Finally let $E_j$ count exceptional numerical edges inside face $j$. Its bounding contacts traverse whole critical levels. Every ordinary edge contributes a distinct fresh prime, while a tied level has two events and three numerical edges. Thus the number of distinct primes in the quotient is no greater than the event count, itself at most $L_j$, and at least $L_j-E_j$. We have
\begin{equation}
0\le L_j-W_j\le E_j,\qquad \sum_{j\le J}E_j=o(c_{J+1}).
\end{equation}
This completes Theorem 2. In particular the cumulative jump size and cumulative face length are asymptotically equal even without a density limit.
\section{Proof of the two-sided renewal law}
\textbf{Relation to gravitational clustering.} For unit-mass particles at positions $X_i$ with $X_{i+1}-X_i=e_i$, the free sticky-particle positions at time $t$ are $X_i-ti$ up to a common translation (Giraud's time convention). At $t=\delta$ these are $-S_i$ up to a constant. The lower convex hull of their cumulative sums is therefore the reflection of our upper concave hull; its faces represent the same clusters. Giraud's finite-system hull description and infinite-system stabilization (Sections 3.2 and 4.1) give this correspondence. His Theorem 2 in Section 4.2 preserves the Poisson-cloud structure, with cluster masses governed by the monodisperse additive coagulation solution, giving the Borel law. In his indexing the cluster containing the tagged initial particle is mass-biased. Conditioning that particle to be the first member of its cluster removes this bias (a cluster of size $m$ has one such member among $m$), giving the contact-rooted formulation and independent masses in both directions. The direct proof below is retained to make the arithmetic application self-contained; it is not offered as a new probabilistic distribution theorem.

We prove Theorem 3 by computing global contact-word probabilities. The case $\delta=0$ is immediate, since the elementary slopes decrease strictly almost surely, every lattice vertex is a contact, and its margin is $e_i$. Assume $\delta\in]0,1[$ below.
\begin{lemma}[Model contact words]
The contact probability at zero is $\alpha$. For prescribed consecutive contacts $0=c_0<c_1<\cdots<c_r=M$ with no contacts between consecutive cuts, writing $m_j=c_j-c_{j-1}$, the probability of this word with corner margins $H_{c_j}^*>t_j$ for $0\le j\le r$, $t_j\ge0$, is
\begin{equation}
\alpha\prod_{j=1}^r p_{m_j}(\delta)\prod_{j=0}^r e^{-t_j}.
\end{equation}
In particular $t_j=0$ gives the unmarked word law.
\end{lemma}
\begin{proof}[Proof of Theorem 3 for $0<\delta<1$]
The contacts and margins are measurable shift-equivariant functions of the iid gaps: shifting the root changes only the irrelevant affine part of the heights. Thus the contact process is stationary and ergodic. The bilateral strong law gives $S_i=-\alpha i+o(|i|)$ and $Y_i=-\alpha i^2/2+o(i^2)$ at both ends. Maximization of $Y_i-\lambda i$ gives cofinal contacts in both directions. The first/last slope reversal on a nonsingleton face, as in Lemma 3, implies $v/(u+1)\to1$ on late positive faces; fitted slopes $M_i$ then satisfy $M_i/i\to-\alpha$. The corner margin $H_i^*=M_i-M_{i+1}$ is shift-covariant in the gaps and $0\le H_i^*\le e_i$. Telescoping and the ergodic theorem give $\E H_0^*=\alpha$. Collinear triples occur with probability zero, since each fixed triple imposes a nontrivial affine equality of finitely many continuous independent gaps.

Let $P$ be $S_0$ minus the least left secant at zero, and $Q$ the greatest right secant minus $S_1$. These finite nonnegative corrections depend only on gaps $i<0$ and $i>0$ respectively; distant secants diverge in the appropriate directions by quadratic growth. The signed margin is $e_0-\delta-P-Q$. Conditional on the exterior, memorylessness gives equality between the mean positive margin and the contact probability. Thus
\begin{equation}
d=\Prob(0\ \text{contact})=e^{-\delta}\E e^{-P}\E e^{-Q}=\E H_0^*=\alpha.
\end{equation}
For a proposed face of length $m$ with internal gaps $x_1,\ldots,x_{m-1}$, let $\mathcal H_m$ be the region where all interior points are strictly below its chord. If $a$ is the chord slope minus the first slope and $b$ the last slope minus the chord slope, then $a,b\ge0$ on this region and $\sum_{j<m}x_j=(m-1)\delta-a-b$. Complete the vector by $x_m=m\delta-\sum_{j<m}x_j=\delta+a+b>0$. It is a point of the simplex of positive gaps summing to $m\delta$. Define $U_0=0$, $U_j=\sum_{h\le j}(\delta-x_h)$, $U_m=0$, $\overline U=m^{-1}\sum_{j=0}^{m-1}U_j$, and $V_r=\sum_{j=0}^{r-1}(U_j-\overline U)$. The integrated bridge satisfies $V_m=0$, and the face condition is $V_r<0$ for $0<r<m$. Rotation of the gaps starting at $s$ transforms the bridge into $V_{s+r}-V_s$ with periodic indices. Outside finitely many hyperplanes, $V$ has a unique cyclic maximum: the centered vector $(U_j-\overline U)$ ranges over the sum-zero hyperplane, so equality of distinct partial sums is nontrivial. Exactly one cyclic rotation therefore satisfies the face condition.

Rotation preserves simplex volume in the first $m-1$ coordinates (Euclidean hyperplane measure divided by $\sqrt m$). Thus
\begin{equation}
\operatorname{vol}(\mathcal H_m)=\frac1m\frac{(m\delta)^{m-1}}{(m-1)!}.
\end{equation}
For $m=1$ the volume is one.

For the proposed word, fix exterior gaps $i<0$ and $i>M$, with left correction $P$ at zero and right correction $Q$ at $M$. Choose internal gaps in each $\mathcal H_{m_j}$, with corrections $a$ at each face's left endpoint and $b$ at its right. Positive corner margins $h_0,\ldots,h_r$ correspond to boundary gaps
\[
e_0=\delta+P+a_0+h_0,\qquad e_M=\delta+b_M+Q+h_r,\qquad e_{c_j}=\delta+b_{c_j}+a_{c_j}+h_j\ (0<j<r).
\]
These conditions are necessary and sufficient up to null sets. Indeed the chords have strict interior domination, their slopes decrease strictly by the interior corner equations, and the two exterior bounds ensure that their lines support the whole path. Conversely, consecutive contacts give exactly these inequalities. The exterior corrections and the internal $a,b$ do not depend on the chosen boundary coordinates (common affine shifts cancel). Changing the boundary variables to the $h$'s is a translation with Jacobian one. Adding the internal and boundary gaps cancels every $a,b$:
\[
\sum_{i=0}^M e_i=(M+1)\delta+P+Q+\sum_{j=0}^r h_j.
\]
Integrating the joint exponential density over $h_j>t_j$, then over internal regions and the two independent exteriors, gives $d\prod_{j=1}^r e^{-m_j\delta}\operatorname{vol}(\mathcal H_{m_j})\prod_{j=0}^r e^{-t_j}$. Equations (15)--(16) give (14). Cofinality ensures the single-face masses sum to one. The conditional mean length is $1/\alpha$: partition the lattice origin according to its last contact at $-a$, $a\ge0$, and apply shift invariance to obtain $1=\sum_{a\ge0}\Prob(0\ \text{contact, next length}>a)=\alpha\E_0 L$, where $\E_0$ denotes expectation given a contact. For a finite vector of lengths and endpoint marks straddling zero, shift its specified leftmost contact to zero in (14). Stationarity gives the same product for the shifted event. Dividing by $\alpha$ proves the two-sided Palm product law for lengths and independent exponential marks (sum over intervening lengths and take unrestricted marks for arbitrary finite selections). The lattice density follows by the ergodic theorem. The strong law for the iid Palm lengths gives their empirical frequencies and mean in both directions; shifting the Palm event to every possible contact root and taking a countable union removes the conditioning for these assertions. This proves Theorem 3.
\end{proof}
\begin{figure}[H]
\centering
\includegraphics[width=.98\linewidth]{figure3.pdf}
\caption{Exact Borel masses for three values of $\alpha$; the right panel uses a logarithmic vertical scale to reveal the tail. Lines connect discrete masses for readability. These are model probabilities (and conditional arithmetic predictions), not observations of the primes.}
\end{figure}
\section{Conditional transfer to the arithmetic hull}
For fixed radius $R\ge1$ restrict the left and right secants to the nearest $R$ vertices on each side. Write $Z_{i,R}=i(\log\ell_{i,R}-\log r_{i,R})$, $H_{i,R}=(Z_{i,R})_+$ and $J_{i,R}=\mathbf{1}_{\{Z_{i,R}\ge0\}}$. Ignore the finitely many initial roots lacking a full left window. Then $H_{i,R}\ge H_i$ and $J_{i,R}\ge I_i$. In the exponential model the corresponding signed margin (additive slopes) is
\[
\begin{gathered}
Z_R=e_0-\delta-P_R-Q_R,\\
P_R=\max_{1\le m\le R}\sum_{h=1}^{m-1}\frac{m-h}{m}(\delta-e_{-h}),\qquad Q_R=\max_{1\le m\le R}\sum_{h=1}^{m-1}\frac{m-h}{m}(\delta-e_h).
\end{gathered}
\]
These formulas follow by averaging successive slopes; the corrections are nonnegative (the length-one sum is zero) and independent of $e_0$. Write $d_R=\Prob(Z_R\ge0)$. Memorylessness gives
\begin{equation}
\Law((Z_R)_+)=(1-d_R)\Dirac_0+d_R\Exp(1),\qquad \E(Z_R)_+=d_R,\qquad d_R\downarrow\alpha.
\end{equation}
The last limit follows from nested local contact events and Lemma 4; the signed margin has no atoms because it is a mixture of translates of a continuous exponential variable.
\begin{lemma}[Local convergence and saturation]
Assume PG. Every fixed vector of global arithmetic contact flags and margins converges jointly in empirical law to its model counterpart. In particular (4) holds.
\end{lemma}
\begin{proof}
On a clean fixed block of bounded gaps, choose the root prime $p$ and a base slope $s_*$. By Lemma 2, all slopes in the block have the form
\[
s_h/s_*=1+(\log p/p)B_h+o(\log p/p),
\]
where the consecutive differences of $B_h$ are $\delta-g_j$ at the corresponding prime roots, with one base value zero. All errors are uniform on the bounded block. A secant is a width-weighted mean of these slopes. Relative widths tend to one, so its normalized first-order increment is the ordinary mean of the corresponding $B_h$, up to $o(1)$. Taking logs, forming extrema and multiplying by $i\sim p/\log p$ yields the signed model margin function on the gap block, up to $o(1)$. All operations on a fixed block are continuous. By PG, bounded-gap restrictions can exhaust the local empirical law, and exceptional roots have density zero by Lemma 1. It follows that the local signed margins converge jointly in empirical law on every fixed collection of roots to their model analogues. The atomless signed-margin law allows thresholding at zero, or at fixed $\eta>0$, in this convergence.

Furthermore the empirical threshold gaps have exponential weak limit by alignment, and their means tend to one by (6). They are uniformly integrable in the asymptotic sense: subtract the mean of $x\wedge K$ from the full mean to get convergence of the mean of $(x-K)_+$, and then send $K\to+\infty$. Lemma 3 dominates every positive local margin by $(1+o(1))\gh_i$, independently of the radius. Thus convergence of local means follows, including exceptional roots, and (1) gives
\[
\frac1N\sum_{i\le N} H_{i,R}\longrightarrow d_R,\qquad \frac1N\sum_{i\le N}(H_{i,R}-H_i)\longrightarrow d_R-\alpha.
\]
For a bounded 1-Lipschitz test $f$, the difference between the local and global margin averages of $f$ is at most the mean margin loss. The local law in (17) and $d_R\downarrow\alpha$ therefore give (4), first sending $N\to+\infty$ at fixed $R$, then $R\to+\infty$. Bounded Lipschitz tests determine weak convergence. Since $\min(1,H_i/\eta)\le I_i$ for $\eta>0$, the limiting mixture gives $\liminf_N D_N\ge\alpha$ by letting $\eta\downarrow0$. Conversely $I_i\le J_{i,R}$, whose empirical mean tends to $d_R$ by local convergence. Letting $R\to+\infty$ gives $D_N\to\alpha$ and, for each fixed $R$,
\begin{equation}
\frac1N\sum_{i\le N}(J_{i,R}-I_i)\longrightarrow d_R-\alpha.
\end{equation}
For finitely many offsets the mean absolute errors of flags and margins are bounded by the sum of their individual mean losses, each tending to $d_R-\alpha$ (fixed shifts do not change these limits). Apply bounded Lipschitz tests on the product of flag and margin coordinates. At fixed $R$ the joint local law follows from the signed-margin convergence and atomlessness at zero. In the model the local flags and positive margins decrease to the global ones; dominated convergence for bounded tests gives the global model law as $R\to+\infty$. Equations (1) and (18) thus yield the claimed joint convergence, without a growing-radius prime-gap estimate.
\end{proof}
\section{Completion of Theorem 4}
Lemma 5 already gives $D_N\to\alpha$. A word consisting of consecutive faces of lengths $m_1,\ldots,m_r$ is the concatenation of $1\,0^{m_j-1}\,1$ with shared endpoints. By Lemma 4 its lattice-rooted limiting frequency is $\alpha\prod p_{m_j}(\delta)$. Dividing by the contact density gives the asserted contact-rooted joint law: at cutoff $N=c_J$ there are $J$ roots, with at most a bounded number of terminal word occurrences affected for fixed word length. For a marked word, impose $H_{c_{j+h}}>t_h$ at the specified endpoints, first with all $t_h>0$. By Lemma 5 these events converge, as the limiting positive marks have continuous distributions at positive thresholds. Equation (14) gives their limiting contact-rooted probability $\prod p_{m_h}(\delta)\prod e^{-t_h}$. Thresholds zero follow by replacing them by small positive thresholds for a lower bound and omitting them for an upper bound. These survival probabilities and the unmarked probabilities (whose sum is one) determine the claimed joint weak laws. In particular the fraction of contacts with zero margin tends to zero, and their empirical margin law is unit exponential.

By (13), at most $o(c_{J+1})=o(J)$ of the first $J$ faces can have $W_j\ne L_j$. For a fixed joint vector the number of affected roots is at most a fixed multiple of this quantity, up to a bounded boundary error. Thus the joint laws, including the marks at the same contacts, transfer to the prime-factor counts. The singleton frequency is $p_1(\delta)=e^{-\delta}$; all but $o(J)$ singleton faces are ordinary first-prime edges, so the additional prime-quotient requirement has the same limit. Finally $j/c_j\to\alpha$ and
\[
\frac1J\sum_{j=1}^J L_j=\frac{c_{J+1}-c_1}{J}\longrightarrow\frac1\alpha.
\]
Equation (13) gives the same limit for $J^{-1}\sum W_j$. This proves Theorem 4, including the first moments without inferring them from weak convergence alone.
\section*{Conclusion}
Supporting-margin conservation gives a common mechanism for unconditional bounds and conditional exact statistics. The direct proof of the known renewal law supplies the model input. The principal arithmetic result is the conservation-based transfer under PG: the exact conditional density, joint jump laws, first moments and exponential contact margins. Removing PG remains open, as does full-range positive contact-rooted frequency. In the latter direction it suffices to prove tightness of transition-rooted face lengths,
\[
\lim_{K\to+\infty}\limsup_{N\to+\infty}\frac1N\sum_{c_{j+1}\le N,\ L_j>K}L_j=0.
\]
Indeed, if (3) gives lower mass $\gamma_M>0$, choose $K$ so the upper tail mass is less than $\gamma_M/2$. The lower intensity of qualifying completed faces of length at most $K$ is then at least $\gamma_M/(2K)$. Taking $N=c_{J+1}$ and $J\le N$ gives positive lower contact-rooted frequency. This tail condition is not proved here; the $o(N)$ locality of a single late face does not imply it. The arithmetic endpoint $\alpha=1$ is outside the present scope.
\paragraph{Formal verification and scope.}
The Lean development checks the conservation and domination results, the 3.454 lower density bound, strict upper density and transition-weighted abundance, and the unmarked Borel renewal law. Under PG it verifies the fixed-window transfer, contact density, spacing and jump product laws, singleton frequencies and first moments. The arithmetic declarations take the complete CA/contact enumerations, shared thresholds and \texttt{CAThresholdScales}, with the relevant PNT, tie multiplicity and sieve premises; the scale limits use PNT and Mertens' theorem in the manuscript. The global continuous margin marks and their joint laws with face lengths remain mathematical proofs only. The Lean density proof uses small-band saturation rather than the margin-first argument here. GitHub Actions built, audited and replayed both projects on 12 December 2026 using Lean 4.35.0 and pinned dependencies. Reported kernel axioms: \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}.

\noindent\url{https://github.com/LouisMlt/ca-contact-jumps-stat}

\noindent Verified commit: \href{https://github.com/LouisMlt/ca-contact-jumps-stat/tree/45e8ecf941495d201b67c9c10a277a113510adab}{\texttt{45e8ecf941495d201b67c9c10a277a113510adab}} (CI run \href{https://github.com/LouisMlt/ca-contact-jumps-stat/actions/runs/49023342525}{49023342525}).
\sloppy
\paragraph{Separate restricted-range formal result.}
The reported theorem \nolinkurl{ca_jump_frequencies_above_three_quarters_of_guardMomentSieve} establishes, for fixed $k$ and $\alpha\in]3/4,1[$, on the same complete CA sequence,
\[
\begin{gathered}
\liminf_N D_N>0,\qquad \liminf_J J^{-1}\#\{j\le J\mid L_j=1,\ b_{j+1}/b_j\ \text{prime}\}>0,\\
\liminf_J J^{-1}\#\{j\le J\mid W_j\ge M\}>0
\end{gathered}
\]
for every fixed positive integer $M$. The declaration takes the genuine CA data, shared thresholds, \texttt{CAThresholdScales}, PNT, classical tie multiplicity, \texttt{MastrostefanoInput}, \texttt{FourthMomentSieve} and \texttt{GuardMomentSieve}. No PG is required. The guard-moment-to-envelope reduction is kernel-checked; the source-to-premise divisor-sum deductions remain external mathematics. The repository records the exact premises, declarations, dependency pins and replay evidence. This implication is kept separate from Theorem 2; no unconditional formalization of the external sieve inputs or independent mathematical peer review is claimed.
\paragraph{AI assistance.}
Generative AI tools produced most of the mathematical strategy, derivations and manuscript text. The author selected the research direction and directed the investigation. Codex assisted with the Lean 4 formalization.
\fussy

\end{document}